\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,tabularx,array,enumitem,needspace}
\usepackage{xurl,xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\hypersetup{pdftitle={A cubic equation and a smooth divisor in the Hilbert scheme of seventeen points},
 pdfauthor={Robert Barritz},
 pdfsubject={Preprint, Version 2, 25 November 2026},
 pdfkeywords={Hilbert scheme of points, smoothability, tangent space, component intersection}}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\A}{\mathbb A}
\newcommand{\cO}{\mathcal O}

\DeclareMathOperator{\Hilb}{Hilb}
\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Spec}{Spec}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\numberwithin{equation}{section}
\setlist[enumerate]{itemsep=3pt,topsep=5pt}
\PaperTitle{A cubic equation and a smooth divisor in the Hilbert scheme of seventeen points}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{2}
\PaperEditionDate{25 November 2026}

\begin{document}
\PaperTitleBlock
\begin{abstract}
At the fifty exceptional parameter pairs of a two-parameter family of length-seventeen algebras, we determine the local ring of the Hilbert scheme. Under the stated field, tangent and smoothing hypotheses, it is the reduced union of two smooth branches of dimensions $277$ and $221$ meeting along a smooth subscheme of dimension $220$. A centered cubic $z$ cuts out the larger branch and restricts to a parameter on the smaller. The completed local ring has $220$ common parameters and transverse parameters $v_1,\ldots,v_{57},z$ with relations $zv_i=0$. The key step is to divide the marked associativity identities with values in the quotient by the first annihilator of $z$. A single exact rank certificate bounds the tangent dimension of this quotient at every embedding of the degree-fifty parameter field.

\end{abstract}
\PaperAssuranceStatus{The local-ring description at the fifty points is provisional. AI reviewers reconstructed the local proof and checked its tangent bounds and the stored smoothing law. The exceptional field, normalized tangent operator and smoothing law come from the preceding paper. No specialist human examination or formal verification is documented.}

\section{The local geometry at the exceptional points}
\label{sec:introduction}

A smoothing establishes membership in the closure of the reduced-points
locus. It leaves open the geometry of that component at the special
point and the scheme structure of its intersection with another
component. The preceding paper \cite{P02}, referred to as P02, supplies a
setting in which both questions can be answered explicitly. Its
two-parameter Cauchy family has precisely fifty smoothable parameter
pairs in embedding dimension thirteen. Here we determine the ambient scheme itself at each of those points. This strengthens the branch and divisor description in Version~1 of this paper \cite{P03v1}.

Write
\[
 H=\Hilb^{17}(\A^{13}_{\C}),
\]
let $S$ be its reduced smoothable component, and let $B$ be the reduced
closure of the translates of homogeneous quotients with Hilbert function
$(1,13,3)$. The precise family and the inherited hypotheses are specified
in Section~\ref{sec:family}. If $p$ is one of the exceptional embedded
points, put $R=\cO_{H,p}$. The centered marked cubic $z$ is defined in
\eqref{eq:cubic}.

\Needspace{8\baselineskip}
\begin{theorem}[The reduced local ring at the fifty exceptional pairs]
\label{thm:main}
Assume the P02 input stated in Section~\ref{sec:premises}. At every one
of the fifty parameter pairs
\[
 P(s)=0,\qquad D(s)t^2=A(s),\qquad t\ne0,
\]
the ambient local ring is reduced and the natural restriction map is an isomorphism
\[
 R\simeq \cO_{B,p}\times_{\cO_{B\cap S,p}}\cO_{S,p}.
\]
There are compatible formal coordinates in which
\begin{equation}\label{eq:ambient-model}
 \widehat R\simeq
 \C[[u_1,\ldots,u_{220},v_1,\ldots,v_{57},z]]/(zv_1,\ldots,zv_{57}).
\end{equation}
The branch ideals in these coordinates are $(z)$ and $(v_1,\ldots,v_{57})$.
In the actual ring, $I_{S,p}=(0:z)=(0:z^\infty)$. More precisely,
\begin{enumerate}[label=\textup{(\arabic*)}]
\item The local ideal of $B$ in the actual ambient local ring is
$I_{B,p}=(z)$, and $\gamma^*z=t^2\epsilon$ along the P02 smoothing arc.
The ring $\cO_{B,p}=R/(z)$ is regular of dimension $277$.
\item The differential of the normalized negative-tangent operator
produces exactly $57$ independent necessary conditions on $T_pS$ in
$T_pH$, and $\operatorname{codim}_{T_pH}T_pS=57$.
The ambient tangent space has dimension $278$ by Theorem~\ref{thm:principal} and its proof.
\item The ring $\cO_{S,p}$ is regular of dimension $221$.
\item The scheme-theoretic intersection satisfies
\[
 \cO_{B\cap S,p}=\cO_{S,p}/(z)
\]
and is regular of dimension $220$. Thus $B\cap S$ is a smooth effective
Cartier divisor on $S$ near $p$.
\end{enumerate}
The quantifier is over embedded parameter pairs, including both signs of
$t$, and does not assert fifty isomorphism classes.
\end{theorem}

The dimensions illustrate the placement of the divisor:
\[
\begin{array}{c|c|c}
\text{local object}&\text{dimension}&\text{tangent dimension at }p\\ \hline
B&277&277\\
S&221&221\\
B\cap S&220&220
\end{array}
\qquad \dim T_pH=278.
\]
For part~(2), the minor in Section~\ref{sec:rank-certificate} gives
at least $57$ conditions. Equality follows in Section~\ref{sec:smoothness}
from the dimension of $S$.

\subsection{Mechanism and proof strategy}

We use the smoothing in two different ways. First, trace centering and a
carefully chosen projection turn a marked cubic product into a function
$z$ with pullback $t^2\epsilon$. The linear correction to the moving
quadratic mark contributes to the product, but the projection kills it.
The translated homogeneous chart has dimension $277$, and the ambient
tangent has dimension at most $278$. The nonzero linear term supplies
the extra tangent direction and forces $z$ to generate the ideal of $B$.

To detect possible extra structure along the intersection, put $J=(0:z)$.
Multiplication identifies $R/J$ with the ideal $zR$ as an $R$-module.
This lets us divide a coefficient in $zR$ once and retain every identity
whose residual is killed by one factor of $z$. Keeping this quotient is
essential: saturation could discard the structure we seek to detect.

For an arbitrary symmetric variation $Q+\eta U$, the divided identities
give $(dL)_Q(U)k+L(Q)k_1=0$ whenever the corresponding tangent factors
through $R/J$. In the moving frame the cubic coordinate acquires a unit factor. Rescaling restores the prescribed normalization of $k$. The characteristic-zero base rank is $77$. A nonzero joint minor
of size $134$ gives at least $57$ conditions, and the inverse-image
argument bounds the tangent dimension of $R/J$ by $221$.
The quotient maps onto the local ring of $S$, itself of dimension $221$.
The dimension bound forces this map to be an isomorphism. Consequently
the two branch ideals intersect in zero. Section~\ref{sec:smoothness}
identifies their fibre product and chooses compatible coordinates on its completion.

\subsection{Related component-intersection results}

Cartwright, Erman, Velasco and Viray describe the intersection of the two
components of $\Hilb^8(\A^4)$ as a prime divisor on the homogeneous
component, with a local Pfaffian description
\cite[Theorem~1.3 and Section~5]{CEVV}. Here the divisor is on the
smoothable component: the centered cubic cuts out $B$ in the ambient
local ring, and its restriction cuts out $B\cap S$ in $S$.
For the Gorenstein locus of $\Hilb^{14}(\A^6)$, Jelisiejew proves
smoothness of the exceptional component and describes the
\emph{set-theoretic} intersection with the smoothable component as the
inverse image of the Iliev--Ranestad divisor
\cite[Theorem~1.1]{Jel14}. These provide concrete precedents for
identifying component intersections; their algebras and constructions
differ from the present family.

Jelisiejew's trivial-negative-tangents theorem
\cite[Theorem~1.2(1) and Section~4]{JelTNT} is part of the context for
P02. The exceptional points considered here have one extra normalized
negative tangent. We differentiate the operator governing that class.
Erman and Velasco's syzygetic invariants give necessary smoothability
conditions for regularity-two schemes
\cite[Theorems~1.2--1.4]{EV}; they do not supply the local equation or
the tangent conditions proved here. The author's point-splitting paper
\cite{P01} treats different families, and none of its completed-local-ring
models is imported. The contribution claimed here is the explicit local
theorem above, with the P02 dependence stated; no absolute priority
assertion is made.

\section{The family, exceptional field and inherited input}
\label{sec:family}

\subsection{The specified embedded algebras}

Let $V=\langle x_1,\ldots,x_{13}\rangle$ and
$W=\langle w_1,w_2,w_3\rangle$, of degrees one and two. Set
\[
 a=(7,29,54,13,69,5,79,46,28,88,31,61),\qquad
 c=(-12,4,17,-9,26,-13,2,6,1,-10,3,5).
\]
For $1\le i\le12$ put $v_i(s)=-i^2+(i^2+a_i)s$.
The third symmetric slice $Q=Q(s,t)$ is
\begin{equation}\label{eq:third-slice}
\begin{aligned}
 Q_{ii}&=c_i\quad(i\le12),& Q_{13,13}&=0,\\
 Q_{ij}&=\frac{v_j-v_i}{i-j}\quad(i<j\le12),&
 Q_{i,13}&=Q_{13,i}=\frac{t}{i-13}\quad(i\le12),
\end{aligned}
\end{equation}
with symmetry on the remaining entries. The parameters $s,t$ are
independent, with $(s,t)\in\C\times\C^\times$. The historical seed file
\path{data/family.json} stores $a$ as \path{seed_v} and $c$ as \path{seed_diagonal}. Its off-diagonal rule is $(u_iv_j-v_iu_j)/(i-j)$ with $u_i=1$ for $i\le12$ and $u_{13}=0$. Its \path{v_added} is the historical $sT_{13}$. Taking $v_{13}=t$ free gives $Q_{i,13}=t/(i-13)$. The bivariate operator of Section~\ref{sec:operator} is in \path{data/operator.json}. Define
\begin{equation}\label{eq:family}
 A(s,t)=\C1\oplus V\oplus W,\qquad
 x_ix_j=\mu_{ij}=\delta_{ij}(w_1+iw_2)+Q_{ij}w_3,\qquad
 W(V+W)=0.
\end{equation}
An off-diagonal symmetric entry is used once in this bilinear formula,
with no factor of two. The images of $x_1,\ldots,x_{13}$ define the
embedding in $\A^{13}$.
The words $x_1^2,x_2^2,10x_1x_3-11x_1x_2$ have $W$-coordinate determinant
$7$. Thus they and the generators provide a uniform marked Hilbert chart,
including parameters where one individual off-diagonal product vanishes.

The exceptional set is
\begin{equation}\label{eq:exception}
 \mathcal E=\{(s,t)\in\C\times\C^\times:
                  P(s)=0,\ D(s)t^2=A(s)\},
\end{equation}
where $P,A,D\in\Z[s]$ have degrees $25,22,20$, respectively.
Here $A(s)$ denotes the polynomial in \eqref{eq:exception}; the two-input
notation $A(s,t)$ denotes the algebra in \eqref{eq:family}.
The full ascending coefficient arrays, with the original P02
normalization, are in \path{data/coordinates.json}.
$P$ is primitive with positive leading coefficient, and the combined
coefficient list of $(A,D)$ is primitive with the leading coefficient of
$D$ positive. Write
\begin{equation}\label{eq:exception-field}
 G=P/\operatorname{lc}(P),\qquad
 K=\Q[s]/(G),\qquad q=A(s)/D(s),\qquad E=K[t]/(t^2-q).
\end{equation}
The P02 input says that $E$ is a field of degree $50$ and that
$q\in K^\times$. Its embeddings in $\C$ give exactly $\mathcal E$.

\subsection{The premises used from P02}
\label{sec:premises}

We use the following specified results of the supplied P02 Version~1,
private source edition R06 \cite{P02}.
\begin{enumerate}[label=\textup{(P\arabic*)}]
\item\label{prem:field}
The exceptional-locus classification and field statement in
Sections~6.1--6.2 identify \eqref{eq:exception}, prove irreducibility of
$P$, nonvanishing of $A,D$ on its roots, and $[E:\Q]=50$.
\item\label{prem:tangent}
The marked multiplication chart computes the embedded tangent space.
The normalized operator has $78$ columns and $1{,}820$ rows.
Section~6.2 proves rank $77$ over $E$, and provides a kernel vector $k$
with $\sigma_{13}(w_3)=q$. We use this rank and normalization when differentiating $L$.
\item\label{prem:smoothing}
Section~7 constructs the homogeneous polynomial law
\begin{equation}\label{eq:smoothing-law}
 \mu_\epsilon=\mu+\epsilon f_1+\epsilon^2f_2+
                      \epsilon^3f_3+\epsilon^4f_4
\end{equation}
over $E[\epsilon]$. The correction $f_r$ lowers basis degree by $r$,
the unit is fixed, and $f_1$ is trace centered. Its $V\times W$ part comes from the kernel in (P2) by the compensated translation of P02 \cite[\S2.3 (7), \S6.2 (40), \S7.1]{P02}. Thus $[w_1]f_1(V,W)=0$ and $[w_2]f_1(x_{13},w_3)=q$. Lemma~7.1 verifies the
$27{,}744$ scalar associativity equations. The marked words stay a basis.
Section~7.3 proves that
every nonzero fibre is geometrically reduced, at every embedding of $E$.
\end{enumerate}
P02 supplies these premises. The local replays contract the stored law
and check the differential rank certificate. The independent checks of
the stored multiplication are described in Section~\ref{sec:assurance}.

\begin{lemma}[Ambient tangent bound]\label{lem:ambient}
At every complex embedding of the exceptional field, $\dim T_pH\le278$.
At the rational parameter $(s,t)=(5,7)$ the corresponding upper bound is $277$.
\end{lemma}

\begin{proof}
First work over $k=\F_{1039}$. For each specialization let
$S_0=k[x_1,\ldots,x_{13}]$, $A=S_0/I$ be the algebra of \eqref{eq:family},
and $I_j$ the degree-$j$ part of $I$. An embedded first-order deformation
assigns to each relation its first-order correction in $A$. This identifies
the Hilbert tangent with $\operatorname{Hom}_{S_0}(I,A)$.
The multiplication map on the $91$ quadratic monomials has rank three.
In all rows of the table below, multiplication $k^{13}\otimes I_2\to (S_0)_3$
has rank $455=\dim (S_0)_3$. Thus the $88$ quadrics generate $I$, and
their linear relations form a space of dimension $13\cdot88-455=689$.

In weight $-1$, choose images of the quadrics in $A_1$. Each linear
relation gives three scalar equations in these $1{,}144$ coefficients
after multiplication into $A_2$. Higher-degree relations have zero
target. In weight $-2$, choose scalar images for the quadrics and impose
the same linear relations in $A_1$. The resulting matrix already kills
all $88$ coefficients. Weight zero contributes $88\cdot3=264$ freely.
All other weights have zero target on the generators. The two matrix
ranks and the resulting total tangent dimensions are
\[
\begin{array}{lrrr}
(s,t)\bmod 1039 & \rank_{-1} & \rank_{-2} & \dim T\\ \hline
(1024,\pm985),\ (259,\pm282) &1130&88&278\\
(5,7),\ (1024,1) &1131&88&277 .
\end{array}
\]
The full replay forms these matrices from \eqref{eq:third-slice}--\eqref{eq:family}
and checks which pairs satisfy \eqref{eq:exception}.

To transfer the bound, localize the subring of $E$ in
Section~\ref{subsec:integral-lift} at the kernel of evaluation at $(1024,985)$. All label gaps and
the determinant $7$ of the three quadratic marks are units there.
The displayed free algebra of rank $17$ is therefore generated by the
$x_i$ and defines a point of the relative Hilbert scheme over this ring.
Pull the relative cotangent sheaf back along this point. It has a finite
presentation, and its fibre is dual to the Hilbert tangent after base
change \cite[Lemmas~29.33.10, 29.33.13 and 33.16.4]{Stacks}. A presentation minor nonzero in
the residue field stays nonzero in the fraction field. Thus the tangent
dimension over $E$ is at most $278$. Extension of scalars along any of
its fifty embeddings preserves this bound. For $(5,7)$ use the same
argument over $\Z_{(1039)}$ with fraction field $\Q$, obtaining $277$.
\end{proof}

\subsection{The normalized operator for an arbitrary third slice}
\label{sec:operator}

The differential below must be taken in all third-slice directions, so
we define $L(Q)$ for an arbitrary symmetric matrix $Q$ near the
specified one, keeping the first two slices $I_{13}$ and
$\Lambda=\operatorname{diag}(1,\ldots,13)$ fixed.
A weight-minus-one law change has coefficients
$h(V,V)\subset V$ and $F_i(W)\subset W$.
Changing quadratic lifts by $\rho:W\to V$ changes them by
\[
 h_{ij}\longmapsto h_{ij}-\rho\mu_{ij},\qquad
 F_i(w)\longmapsto F_i(w)+\mu(x_i,\rho w).
\]
The identity slice uniquely allows the first component of all $F_i$ to
be set to zero. Write the other two functionals as $\sigma_i,\tau_i$.
The first-slice associativity equations make
$H_{ij\ell}=[x_\ell]h_{ij}$ fully symmetric.
A compensated translation with vector $\xi$ has
\begin{equation}\label{eq:translation}
\begin{aligned}
 H_{ij\ell}&=\xi_i\delta_{j\ell}+\xi_j\delta_{i\ell}
                                     +\xi_\ell\delta_{ij},\\
 \sigma_i&=(-i\xi_i,\xi_i,0),&
 \tau_i&=(-(Q\xi)_i,0,\xi_i).
\end{aligned}
\end{equation}
To set $H_{iii}=0$ uniquely we divide by $3$. The elimination below
also divides by the nonzero label gaps, whose absolute values are
$1,\ldots,12$. These integers must be units in the coefficient ring.
The quadratic marks require $7$ to be a unit, and trace centering
requires $17$. All are units in $E$, in $\C[\eta]/(\eta^2)$, and in
the model of Section~\ref{subsec:integral-lift} over $\mathbb Z_{(1039)}$.

For a sorted triple $a\le b\le c$ with $a<c$, put
\begin{equation}\label{eq:H}
 H_{abc}=\frac{\sigma_a(\mu_{bc})-\sigma_c(\mu_{ab})}{c-a},
 \qquad H_{aaa}=0,
\end{equation}
and extend by symmetry. The fixed nonzero label gaps are the only
denominators introduced in this elimination. Define the pairings
\begin{equation}\label{eq:pairings}
 E_{ij\mid\ell}=\ell H_{ij\ell}+\sigma_\ell(\mu_{ij}),\qquad
 \Phi_{ij\mid\ell}=\sum_{m=1}^{13}Q_{\ell m}H_{ijm}
                                      +\tau_\ell(\mu_{ij}).
\end{equation}
The indexed symbol $E_{ij\mid\ell}$ denotes a scalar pairing over the coefficient field $E$. In the chosen gauge, $H_{ij\ell},E_{ij\mid\ell},\Phi_{ij\mid\ell}$ are respectively the $w_1,w_2,w_3$ coordinates of $\mu(h_{ij},x_\ell)+F_\ell(\mu_{ij})$ \cite[\S2.3]{P02}. The first is already symmetric. The four differences below impose symmetry on the other two.

For each sorted triple $i\le j\le\ell$, in lexicographic order, the four
rows of $L(Q)$ are
\begin{equation}\label{eq:rows}
 E_{ij\mid\ell}-E_{i\ell\mid j},\quad
 \Phi_{ij\mid\ell}-\Phi_{i\ell\mid j},\quad
 E_{ij\mid\ell}-E_{j\ell\mid i},\quad
 \Phi_{ij\mid\ell}-\Phi_{j\ell\mid i}.
\end{equation}
Zero rows are retained. The columns, for $i=1,\ldots,13$ in order, are
\[
 \sigma_i(w_1),\ \sigma_i(w_2),\ \sigma_i(w_3),\
 \tau_i(w_1),\ \tau_i(w_2),\ \tau_i(w_3).
\]
There are $4\binom{15}{3}=1{,}820$ rows and $6\cdot13=78$ columns.
The formula contracts over all thirteen labels and imposes no Cauchy
condition on a variation of $Q$. Each matrix entry has degree at most
two in $Q$. The kernel coordinate $\sigma_{13}(w_3)$ has zero-based
column index $74$.

\section{The centered cubic and the homogeneous component}
\label{sec:centered-cubic}

We work on an embedded Hilbert chart: the images of the polynomial
variables are distinguished generators, and changes of quadratic lifts do
not identify different embedded points.  Write $V=\langle x_1,\ldots,x_{13}\rangle$
and $W=\langle w_1,w_2,w_3\rangle$ at the homogeneous point.  Its multiplication
is
\[
 \mu(x_i,x_j)=\delta_{ij}w_1+i\delta_{ij}w_2+Q_{ij}w_3,
 \qquad VW=W^2=0.
\]
Lemma~\ref{lem:ambient} supplies the ambient tangent bounds. We use the
P02 smoothing law and its reduced generic fibre as specified in Section~\ref{sec:premises}.

\subsection{The marked chart and its homogeneous subchart}

Let $\mathcal A$ be the rank-$17$ universal algebra on an open neighborhood
of the point.  The trace of a multiplication operator is intrinsic to this
algebra.  Define its centered generators by
\begin{equation}\label{eq:centering-cubic}
 y_i=x_i-\frac{\operatorname{Tr}(M_{x_i})}{17}\,1
 \qquad(1\leq i\leq13)
\end{equation}
and the three quadratic marks by
\begin{equation}\label{eq:normalized-marks-cubic}
 \begin{split}
 b_3&=(10y_1y_3-11y_1y_2)/7,\\
 b_2&=y_2^2-y_1^2-16b_3,\\
 b_1&=y_1^2-b_2+12b_3.
 \end{split}
\end{equation}
We restrict to the open set where $1,y_1,\ldots,y_{13},b_1,b_2,b_3$ is a
basis.  This open set contains every point under discussion.  Indeed, at
the special fibre the three unnormalized marks have $W$-coordinates
\[
 y_1^2=(1,1,-12),\qquad y_2^2=(1,2,4),\qquad
 10y_1y_3-11y_1y_2=(0,0,7).
\]
Their determinant is $7$, and the normalization in
\eqref{eq:normalized-marks-cubic} gives $b_a=w_a$.

For an element $u\in\mathcal A$, let $[b_a]u$ denote its coefficient in this
basis.  Set
\begin{equation}\label{eq:cubic}
 z=\bigl([b_2]-13[b_1]\bigr)(y_{13}b_3).
\end{equation}
The term ``cubic'' refers to the three centered generators in this marked
product; $z$ is a regular coordinate function on the chart, not an
unmarked polynomial on the entire Hilbert scheme.  Traces, universal
multiplication and coordinates in an invertible frame are regular, so
\eqref{eq:cubic} is well-defined on the indicated open set.

The translated homogeneous locus in this open set has a particularly
simple scheme structure.  In centered coordinates its equations say that
$y_i y_j\in\langle b_1,b_2,b_3\rangle$ and
\[
 y_i b_a=0,\qquad b_a b_b=0.
\]
Choose the images of the $91$ quadratic words in a rank-three quotient of
$\operatorname{Sym}^2V$, requiring the three independent marks to have the
prescribed images.  There are
\[
 3\cdot91-3\cdot3=264
\]
free coefficients.  Every such choice gives an associative algebra:
all products of three centered generators vanish, and the marks ensure
that the distinguished generators generate the algebra.  Translation
adds $13$ free parameters.  They are recovered from the resulting
multiplication table by $\operatorname{Tr}(M_{x_i})/17$, since multiplication
by each centered generator has trace zero.  These constructions are
inverse over coefficient rings, not only on closed points.  Thus the
translated homogeneous locus is a closed smooth affine subchart of
dimension
\begin{equation}\label{eq:homogeneous-dimension}
 264+13=277.
\end{equation}
Write $U$ for the marked open set and $Z_{\rm hom}$ for this subchart.
Every translate in $U$ is recovered by the trace coordinates, and every
point of $Z_{\rm hom}$ is such a translate. Since $Z_{\rm hom}$ is
closed and reduced in $U$, the reduced closure satisfies
$B\cap U=Z_{\rm hom}$ as schemes. Centered triple products vanish on
this subchart, so \eqref{eq:cubic} gives $z\in I_{B,p}$.

To see why $B$ is a component of $H$, consider a nonexceptional point. The global translated homogeneous family is irreducible, being the
image of the translated Grassmannian of
rank-three quotients of $\operatorname{Sym}^2V$.  At $(s,t)=(5,7)$, Lemma~\ref{lem:ambient} bounds the ambient tangent dimension by $277$. The smooth $277$-dimensional homogeneous subchart forces the
ambient local dimension to be $277$, so the ambient local ring is regular
at that point. A regular local ring is a domain, so a unique irreducible component passes through this point. It contains the irreducible closed locus $B$. Both have dimension $277$, so they coincide. At an
exceptional point the ambient bound from Lemma~\ref{lem:ambient} is
\begin{equation}\label{eq:ambient-tangent-cubic}
 \dim T_pH\le 264+13+1=278.
\end{equation}
The arc below will supply the matching lower bound inside $H$.

\subsection{The exact pullback, including the moving mark}

Work first over the exceptional field $E$ and use the P02 polynomial law
\[
 \mu_\epsilon=\mu+\epsilon f_1+\epsilon^2f_2+
                 \epsilon^3f_3+\epsilon^4f_4
\]
in the original free basis $1,x_1,\ldots,x_{13},w_1,w_2,w_3$.
Give this basis degrees $0,1,\ldots,1,2,2,2$.  Every $f_r$ lowers the sum of
input degrees by $r$.  By (P3) the first cochain has the following normalization.
\begin{enumerate}
 \item the first-order traces of the $13$ generator multiplications are zero;
 \item the $W$-valued first cochain on $V\times W$ has zero $w_1$ coordinate;
 \item $[w_2]f_1(x_{13},w_3)=\sigma_{13}(w_3)=q$.
\end{enumerate}
These are compatible with the trace correction used in constructing the
law.  Before trace correction, P02's normalized kernel has
$\sigma_{13}(w_3)=q$.  A compensated translation with parameter $\xi$ has
\[
 \sigma_i=(-i\xi_i,\xi_i,0).
\]
Its $w_3$ input therefore contributes zero to $\sigma_i$, and the
compensated correction preserves both the zero first component and the
stated $q$ coordinate.

The grading makes the trace statement exact in $\epsilon$.  A diagonal
coefficient of multiplication by $x_i$ can occur only in order one: its
output and second input have equal degree.  Since those first-order
traces vanish, $\operatorname{Tr}(M_{x_i})=0$ identically.  Thus
\eqref{eq:centering-cubic} pulls back to $y_i=x_i$ along the entire law.
Likewise the normalized quadratic marks have the form
\begin{equation}\label{eq:moving-marks-cubic}
 b_a=w_a+\epsilon h_a+\epsilon^2c_a1,
 \qquad h_a\in V\otimes E,\quad c_a\in E.
\end{equation}
Their $W$-coordinate block is exactly the identity.  The change from
$(1,x,w)$ to $(1,x,b)$ is triangular with determinant one, so the marked
chart remains valid along the law.  Moreover, taking a $b_a$ coordinate
is exactly the same as taking the corresponding old $w_a$ coordinate;
lower-degree corrections in the basis cannot alter its top-coordinate
block.

The first-order correction $h_3$ in \eqref{eq:moving-marks-cubic} must be
included in the contraction.  The whole $W$-part of $x_{13}b_3$ is
\begin{equation}\label{eq:full-cubic-contraction}
 \epsilon\bigl(f_1(x_{13},w_3)+\mu(x_{13},h_3)\bigr)_W.
\end{equation}
Indeed, $\mu(V,W)=0$; higher cochains on $V\times W$ have output in $V$
or in the scalars, and the remaining terms from
\eqref{eq:moving-marks-cubic} have the same lower output degrees.
Put $\lambda=[w_2]-13[w_1]$.  The first two multiplication slices give
\[
 \mu(x_{13},x_{13})=w_1+13w_2,\qquad
 \mu(x_{13},x_j)=\frac{t}{j-13}w_3\quad(j<13).
\]
Consequently
\begin{equation}\label{eq:mark-correction-cancels}
 \lambda\mu(x_{13},V)=0.
\end{equation}
Applying $\lambda$ to \eqref{eq:full-cubic-contraction} kills the entire
moving-mark correction.  The remaining contraction is
\[
 \lambda f_1(x_{13},w_3)=q-13\cdot0=q.
\]
We obtain the exact polynomial identity
\begin{equation}\label{eq:cubic-pullback}
 \boxed{\gamma^*z=q\epsilon=t^2\epsilon.}
\end{equation}
The weight argument and the unchanged top-coordinate block account for
all orders, not only the first jet.  The characteristic-zero contraction
of the archived expanded law checks these same assertions directly; the
long coefficient arrays and its replay are in the companion.

Since $q\in E$ is a unit, every embedding $E\hookrightarrow\mathbb C$
sends it to a nonzero complex number.  Therefore
\eqref{eq:cubic-pullback} holds, with nonzero coefficient, at every one of
the $50$ specified parameter pairs.  This includes both signs of $t$;
it does not count isomorphism classes of the resulting algebras.

The associative marked law defines an embedded family. At any complex
embedding, P02 \cite[\S7.3, (48)]{P02} gives the determinant of the trace pairing in the free basis $(1,x_i,w_j)$ at the chosen coupling $t$,
$\Delta(t,\epsilon)=\epsilon^{38}\Delta(t,1)$ with $\Delta(t,1)\ne0$.
Over $\C((\epsilon))$ it is a unit, so the finite free generic fibre is
\'etale \cite[Lemma~49.3.1]{Stacks}. Thus the generic point of the arc
$\gamma:\operatorname{Spec}\C[[\epsilon]]\to H$ lands in the open
locus of geometrically reduced schemes. That locus has reduced closure
$S$. Every local equation of $S$ pulls back to zero in $\C((\epsilon))$
and hence in its subring $\C[[\epsilon]]$. The whole arc therefore
factors through $S$. Its closed point $p$ represents the original
nonreduced algebra.

\subsection{The principal ideal in the actual ambient local ring}

\begin{theorem}[The homogeneous component ideal]\label{thm:principal}
At every exceptional parameter pair, the local ideal of the reduced
translated homogeneous component in the actual ambient Hilbert local
ring is generated by the centered cubic:
\[
 I_{B,p}=(z)\subset\mathcal O_{H,p}.
\]
\end{theorem}

\begin{proof}
Let $R=\mathcal O_{H,p}$, with maximal ideal $\mathfrak m$.
We have proved $z\in I_{B,p}$.  The formal arc maps $\mathfrak m$
into $(\epsilon)$ and maps $z$ to $q\epsilon\notin(\epsilon^2)$; hence
\[
 z\notin\mathfrak m^2.
\]
Because $z$ vanishes on $B$, its differential kills the
$277$-dimensional $T_pB$. On the arc tangent,
$dz_p(\gamma'(0))=q\ne0$. This gives $\dim T_pH\ge278$ independently
of the ideal equality we seek. Bound~\eqref{eq:ambient-tangent-cubic}
gives equality. Quotienting by $z$ now removes one cotangent direction, so
\[
 \operatorname{edim} R/(z)=277.
\]
There is a surjection
\[
 R/(z)\longrightarrow R/I_{B,p}=\mathcal O_{B,p},
\]
and the target is regular of dimension $277$ by the homogeneous subchart.
Therefore
\[
 277\leq\dim R/(z)\leq\operatorname{edim}R/(z)=277.
\]
The source is a regular local ring, hence a domain
\cite[Lemma~10.106.2]{Stacks}.  If its prime ideal
$I_{B,p}/(z)$ were nonzero, a chain of primes in the quotient could be prefixed
by the zero prime of this domain, forcing the quotient to have strictly
smaller dimension.  This contradicts the dimension $277$ of the target.
Thus
\begin{equation}\label{eq:ambient-principal-ideal}
 \boxed{I_{B,p}=(z)\quad\hbox{in }\mathcal O_{H,p}.}
\end{equation}
This argument requires neither reduction nor completion of the ambient
Hilbert scheme.  In particular it proves equality of ideals in the
possibly nonreduced local ring actually under consideration.
\end{proof}

The image of $z$ in the local domain $\mathcal O_{S,p}$ is nonzero, by
\eqref{eq:cubic-pullback}, and is a nonunit.  Already at this stage the
scheme-theoretic intersection is therefore the effective Cartier divisor
\[
 \mathcal O_{B\cap S,p}=\mathcal O_{S,p}/(z).
\]
The subsequent tangent argument proves that $\mathcal O_{S,p}$ is regular.
After that result, the same order-one identity shows that the class of
$z$ is a member of a minimal regular system of parameters, proving
regularity of this quotient as well.  The particular smoothing arc has
contact order one with this divisor; no normal-crossings description of
the entire ambient Hilbert scheme is implicit in this assertion.


\section{Divided associativity in the first annihilator quotient}
\label{sec:divided}

Put $J=(0:z)$, $T=(0:z^\infty)$, $R_X=R/J$, and $X=\Spec R_X$.
The arc through $p$ has $\gamma^*z=q\epsilon$ and factors through
the reduced irreducible component $S$. Thus $z$ has nonzero image in
the domain $\cO_{S,p}$. Every element killed by a power of $z$ has
zero image there. In particular $J\subseteq T\subseteq I_{S,p}$ and
there is a local surjection
\begin{equation}
 R_X\twoheadrightarrow\cO_{S,p}.
 \label{eq:saturated-surjection}
\end{equation}
Our task is to determine its kernel. We work with $X$ throughout the
tangent calculation, while $J$ may still be strictly smaller than $T$.

Use the centered basis $1,y_1,\ldots,y_{13},b_1,b_2,b_3$ constructed above. Write $V=\langle y_1,\ldots,y_{13}\rangle$ and $W=\langle b_1,b_2,b_3\rangle$ for the coordinate summands, and write
\[
 y_i y_j=a_{ij}1+h_{ij}+\mu_{ij},
 \qquad h_{ij}\in V,\quad\mu_{ij}\in W.
\]
For $w\in W$, let $F_i(w)$ be the $W$-coordinate of $y_iw$. On the centered homogeneous chart, both $h$ and $F$ vanish. The established equality $I_{B,p}=(z)$ therefore makes every coefficient of $h$ and $F$ a multiple of $z$ in $R$. Multiplication by $z$ induces the $R$-module isomorphism
\[
 R/J\longrightarrow zR,\qquad [a]\longmapsto za.
\]
Choose representatives $h=z h'$ and $F=zF'$ in $R$. Their classes
$\widehat h=[h']$ and $\widehat F=[F']$ in $R_X$ are well defined.
For each residual $G$ below we first establish $zG=0$ in $R$,
which gives $[G]=0$ in $R_X$.

\begin{lemma}[Divided identities]
\label{lem:divided-identities}
In $R_X$, the expression
\begin{equation}
 \mu(\widehat h_{ij},y_\ell )+\widehat F_\ell (\mu_{ij})
 \label{eq:divided-triple}
\end{equation}
is symmetric in $i,j,\ell$. In addition,
\begin{align}
 \widehat h_{11}=\widehat h_{22}=0,
 &\qquad 10\widehat h_{1,3}-11\widehat h_{1,2}=0,
 \label{eq:divided-marks}\\
 \sum_{j=1}^{13}[y_j]\widehat h_{ij}
 +\operatorname{Tr}(\widehat F_i)&=0,
 \label{eq:divided-trace}\\
 ([b_2]-13[b_1])\widehat F_{13}(b_3)&=1.
 \label{eq:divided-cubic}
\end{align}
\end{lemma}

\begin{proof}
In the original ring the $W$-coordinate of $(y_iy_j)y_\ell$ is
\[
 \mu(h_{ij},y_\ell)+F_\ell(\mu_{ij})
 =z\{\mu(h'_{ij},y_\ell)+F'_\ell(\mu_{ij})\}.
\]
The term $a_{ij}y_\ell$ contributes no $W$-coordinate. Associativity
kills $z$ times each permutation difference of the expression in braces.
Those differences belong to $J$, proving \eqref{eq:divided-triple}.
The defining quadratic words give $10h_{1,3}-11h_{1,2}=0$,
$h_{22}-h_{11}=0$, and $h_{11}=0$ in $R$. The diagonal entries of
multiplication by the centered $y_i$ sum to zero, giving
$\sum_j[y_j]h_{ij}+\Tr(F_i)=0$ there as well. Factoring out one $z$
in each equation proves \eqref{eq:divided-marks} and
\eqref{eq:divided-trace} in $R_X$. Finally, with
$\lambda=[b_2]-13[b_1]$, the definition of the cubic gives
$z(\lambda F'_{13}(b_3)-1)=0$ in $R$. Hence
$\lambda\widehat F_{13}(b_3)=1$ in $R_X$.
\end{proof}

These quotient functions can now be pulled back to any dual-number
point of $X$, even one on which $z$ itself maps to zero.

The tangent argument uses the triple symmetry \eqref{eq:divided-triple}
and the cubic normalization \eqref{eq:divided-cubic}. Equations
\eqref{eq:divided-marks} and \eqref{eq:divided-trace} record the marks
and trace of the centered representative.

\subsection{Transport to a varying third slice}
\label{subsec:moving-frame}

Let $\eta^2=0$ and let $U$ range over all symmetric $13\times13$ matrices. The homogeneous multiplication law with slices
\[
 (I,\Lambda,Q+\eta U),\qquad
 \Lambda=\operatorname{diag}(1,\ldots,13),
\]
gives an embedded flat family in the marked Hilbert chart and hence a linear map
\[
 \mathcal D:\operatorname{Sym}_{13}\longrightarrow T_pH.
\]
No Cauchy relation is imposed on $U$.

Suppose $\mathcal D(U)\in T_pX$. Pull the identities of Lemma~\ref{lem:divided-identities} back to this family. To identify the resulting equations with the operator $L(Q+\eta U)$, one must account for the moving quadratic marks. In the displayed slice basis $w_1,w_2,w_3$, put
\begin{align*}
 c_3&=(10U_{1,3}-11U_{1,2})/7,\\
 c_2&=U_{2,2}-U_{1,1}-16c_3,\\
 c_1&=U_{1,1}-c_2+12c_3.
\end{align*}
Direct substitution in the three words gives
\begin{equation}
 b_1=w_1+\eta c_1w_3,\qquad
 b_2=w_2+\eta c_2w_3,\qquad
 b_3=(1+\eta c_3)w_3.
 \label{eq:moving-three-marks}
\end{equation}
This frame change is invertible and leaves the first two coordinate functionals unchanged. The first two slices are $I,\Lambda$ in both frames. The third slice in the $b$-frame is $Q+\eta(U-c_1 I-c_2\Lambda-c_3Q)$; in the fixed $w$-frame it is $Q+\eta U$. We transport the normalization along with the divided identities.

We recall the two normalizations from P02, Sections~2.2--2.3, with enough detail to explain their validity over this base. Changing a quadratic lift by $\rho:W\to V$ acts on a weight-minus-one solution by
\begin{equation}
 h_{ij}\longmapsto h_{ij}-\rho\mu_{ij},\qquad
 F_i(w)\longmapsto F_i(w)+\mu(y_i,\rho w).
 \label{eq:lift-gauge}
\end{equation}
The identity slice makes the choice killing $[w_1]F_i(w)$ unique for every $w$. The first component of \eqref{eq:divided-triple} then makes $H_{ij\ell}=[y_\ell ]h_{ij}$ fully symmetric. A compensated translation by $\xi$ adds
\begin{equation}
 \xi_i\delta_{j\ell}+\xi_j\delta_{i\ell}+\xi_\ell \delta_{ij}
 \label{eq:compensated-H}
\end{equation}
to $H_{ij\ell}$, so division by $3$ sets $H_{iii}=0$. In the gauge with zero first component, its other coordinates are
\[
 \sigma_i=(-i\xi_i,\xi_i,0),\qquad
 \tau_i=\bigl(-((Q+\eta U)\xi)_i,0,\xi_i\bigr).
\]
These operations preserve the triple-product equations. A lift change also preserves the trace equation; a compensated translation can change the trace and is being used only to choose the quotient representative from P02.

The nonzero normalized class survives these operations. For every third slice with the fixed first two slices,
\begin{equation}
 ([w_2]-13[w_1])\mu_\eta(y_{13},V)=0.
 \label{eq:projection-annihilates}
\end{equation}
Indeed its value on $\mu_\eta(y_{13},y_j)$ is
$(j-13)\delta_{13,j}=0$. Thus \eqref{eq:lift-gauge} leaves the cubic functional unchanged, and compensated translations have zero $\sigma_{13}(w_3)$ coordinate. Equations \eqref{eq:divided-cubic} and \eqref{eq:moving-three-marks} consequently become
\[
 (1+\eta c_3)\sigma_{13}(w_3)=1.
\]
The coordinate is a unit, rather than necessarily the literal constant $1$. Multiplying the solution by $q(1+\eta c_3)$ normalizes it to $\sigma_{13}(w_3)=q$. This is the normalization of the fixed P02 kernel vector $k$.

The elimination in \eqref{eq:H} and the pairings in
\eqref{eq:pairings} now apply with $Q+\eta U$ in place of $Q$.
Every denominator is a fixed nonzero label gap, so this step is valid
over the dual numbers. By the coordinate interpretation after \eqref{eq:pairings}, their four differences are precisely the rows
of $L(Q+\eta U)$ in \eqref{eq:rows}. The one-dimensional closed-point kernel and its nonzero normalization identify our solution as $k+\eta k_1$ for some $k_1$. Consequently
\begin{equation}
 \mathcal D(U)\in T_pX\quad\Longrightarrow\quad
 (dL)_Q(U)k+L(Q)k_1=0.
 \label{eq:tangent-necessity}
\end{equation}
The derivative in this formula holds $k$ fixed. It is neither the derivative of a chosen family of kernel vectors nor a derivative restricted to the two Cauchy parameters.

\begin{proposition}[From test directions to ambient codimension]
\label{prop:inverse-image-bound}
Let
\[
 \Psi:\operatorname{Sym}_{13}\longrightarrow\operatorname{coker}L(Q),
 \qquad U\longmapsto[(dL)_Q(U)k].
\]
Then
\begin{equation}
 \operatorname{rank}\Psi\le\dim(T_pH/T_pX).
 \label{eq:ambient-codim-bound}
\end{equation}
\end{proposition}
\begin{proof}
Equation \eqref{eq:tangent-necessity} gives
$\mathcal D^{-1}(T_pX)\subseteq\ker\Psi$. Therefore
\begin{align*}
 \operatorname{rank}\Psi
 &\le\operatorname{codim}_{\operatorname{Sym}_{13}}\mathcal D^{-1}(T_pX)\\
 &=\operatorname{rank}\bigl(\operatorname{Sym}_{13}\longrightarrow T_pH/T_pX\bigr)\\
 &\le\dim(T_pH/T_pX).
\end{align*}
Neither injectivity nor surjectivity of $\mathcal D$ is required.
\end{proof}

\section{An exact certificate for fifty-seven conditions}
\label{sec:rank-certificate}

We specify the derivative matrix and the determinant convention before using the arithmetic certificate. Generator labels are one-based. Indices into matrices and machine-readable lists are zero-based.

Use the $78$ columns and $1{,}820$ rows in the order fixed in
Section~\ref{sec:operator}, including the zero rows and the contraction
over all thirteen labels.

The variation basis consists of the $91$ upper-triangular pairs $(a,b)$, $a\le b$, in lexicographic order. For $a=b$ the matrix $U_{ab}$ has a single diagonal $1$; for $a<b$ it has a $1$ in each of the two symmetric positions. There is no further factor of two. Set
\[
 N_{*,ab}=(dL)_Q(U_{ab})k,\qquad \mathcal M=[\,L\mid N\,].
\]
Thus $\mathcal M$ has $169$ columns; variation column $j$ has augmented index $78+j$.

\subsection{The product-rule calculation}
For fixed $k$, write a dot for differentiation in direction $U$. For sorted $a\le b\le c$, $a<c$, equations \eqref{eq:H}--\eqref{eq:pairings} give
\begin{align}
 \dot H_{abc}
 &=\frac{\sigma_a(w_3)U_{bc}-\sigma_c(w_3)U_{ab}}{c-a},
 &\dot H_{aaa}&=0,\label{eq:derivative-H}\\
 \dot E_{ij|\ell}&=\ell\dot H_{ij\ell}+\sigma_\ell (w_3)U_{ij},\label{eq:derivative-E}\\
 \dot\Phi_{ij|\ell}
 &=\sum_{a=1}^{13}\bigl(U_{\ell a}H_{ija}+Q_{\ell a}\dot H_{ija}\bigr)
       +\tau_\ell (w_3)U_{ij}.\label{eq:derivative-Phi}
\end{align}
Extend $\dot H$ symmetrically, then take the four differences in \eqref{eq:rows}. For example,
\begin{align*}
 \frac{d}{d\eta}\bigl(E_{12|13}-E_{1,13|2}\bigr)
 &=\frac{11}{12}\sigma_1(w_3)U_{2,13}
   +\frac{1}{12}\sigma_{13}(w_3)U_{1,2}
   -\sigma_2(w_3)U_{1,13}.
\end{align*}
For the variation $U_{1,2}$ alone this entry is $q/12$. The third-slice derivative \eqref{eq:derivative-Phi} includes both the variation of the coefficient $Q_{\ell a}$ and that of $H_{ija}$; omitting either would change the conditions.

\subsection{The ordered minor and its elimination}
\label{subsec:ordered-minor}
The file \path{data/rank.json} in the companion specifies $134$ rows and $134$ columns of $\mathcal M$. Its base columns are exactly
\[
 A_0=(0,1,\ldots,76),
\]
so base column $77$ is omitted; the remaining $57$ columns are variation columns. Let $R_0$ be the recorded increasing row list and let $V_0$ be the selected variation list after subtracting $78$ from its augmented column indices. The accompanying \path{data/verified.json} splits $R_0$ into an ordered list $I_0$ of $77$ base rows and its remaining ordered list $K_0$ of $57$ rows. These complete lists, and the direct verifier implementing the stated formulas, are in the companion; long index arrays are not needed in the article.

At the specialization
\begin{equation}
 p_0=1039,\quad s=1024,\quad t=985,\quad q=838,
 \label{eq:good-specialization}
\end{equation}
all entries are defined and the exact modular calculation gives
\begin{equation}
 \det \mathcal M_{R_0,A_0\cup(78+V_0)}=891,\qquad
 \det L_{I_0,A_0}=618.
 \label{eq:base-joint-dets}
\end{equation}
Here and below a determinant value in this subsection denotes its residue modulo $1039$. The Schur-complement matrix
\begin{equation}
 N_{\mathrm{red}}=N_{K_0,*}
       -L_{K_0,A_0}(L_{I_0,A_0})^{-1}N_{I_0,*}
 \label{eq:schur-conditions}
\end{equation}
has $57$ rows and $91$ columns, and
\begin{equation}
 \det (N_{\mathrm{red}})_{*,V_0}=165.
 \label{eq:schur-det}
\end{equation}
The permutation from $R_0$ to $(I_0,K_0)$ has sign $-1$, so these values satisfy
\[
 -618\cdot165\equiv891\pmod{1039}.
\]
This fixes the sign convention as well as nonvanishing.

The conditions in \eqref{eq:schur-conditions} are conditions modulo the full image of $L$, not just its selected columns. Indeed P02 gives $\operatorname{rank}_E L=77$, and $L_{I_0,A_0}$ is invertible over $E$ by the lifting argument below. Consequently the selected $77$ columns span $\operatorname{im}L$; the row operator used in \eqref{eq:schur-conditions} annihilates all $78$ columns. The recorded modular comparison checks this annihilation directly as well. Thus \eqref{eq:schur-conditions} applied to $U$ must vanish whenever $\mathcal D(U)\in T_pX$.

\subsection{Lifting the certificate to every complex embedding}
\label{subsec:integral-lift}
A finite-field lower bound alone is insufficient unless it evaluates the same characteristic-zero matrix and normalized kernel. We make that connection explicitly.

Let $Z=\mathbb Z_{(1039)}$ and let $G=P/\operatorname{lc}(P)$. The recorded coordinate arrays give
\[
 \operatorname{lc}(P)\equiv187,
 \qquad(P(1024),A(1024),D(1024))\equiv(0,793,575).
\]
In particular $G\in Z[s]$ is monic and $D(1024)$ is a unit. Form
\begin{equation}
 R_1=(Z[s]/(G))[1/D(s)],\qquad
 R_2=R_1[t]/(t^2-A(s)/D(s)).
 \label{eq:integral-model}
\end{equation}
By the inherited irreducibility and degree-$50$ field presentation, $R_1$ embeds in $\mathbb Q[s]/(G)$ and $R_2$ embeds in $E$. For the first statement use freeness of a monic quotient over $Z$, followed by localization. For the second, the basis $1,t$ is linearly independent in the quadratic extension $E$. Thus \eqref{eq:integral-model} is an actual subring of the field in which the determinant is to be proved nonzero.

All fixed label gaps and the divisors $2,3,7,17$ are units in $Z$; all rational operator coefficients are also integral at this prime. Evaluation at $(s,t)=(1024,985)$ is a ring map to $\mathbb F_{1039}$, since
\[
 793/575\equiv838\equiv985^2.
\]
Put $\delta=\det L_{I_0,A_0}$ and invert it in $R_2$. This localization is allowed by its residue $618$. To lift the kernel using the same base ordering, set $v_{77}=1$ and solve
\[
 v_{A_0}=-(L_{I_0,A_0})^{-1}L_{I_0,77}.
\]
The selected columns are independent over $E$, and the inherited rank is exactly $77$. Hence $Lv=0$ on all $1820$ rows, not only the selected $77$. At the stated reduction the kernel normalized by $k_{74}=q$ has $k_{77}=638$. Scaling to $v_{77}=1$ gives
\[
 v_{74}=q/k_{77}\equiv838/638\equiv1011\ne0.
\]
Localize once more at $v_{74}$ and put
\[
 k=(q/v_{74})v.
\]
This is the unique normalized characteristic-zero kernel with $k_{74}=q$, so its reduction is exactly the vector used in \eqref{eq:base-joint-dets}. This reconstruction avoids assuming good reduction of an unexplained list of saved kernel coefficients.

The derivative matrix, the Schur complement, and their displayed minors belong to this localized subring of $E$. Their nonzero residues therefore prove nonzero elements of $E$. In particular
\begin{equation}
 \operatorname{rank}_E[\,L\mid N\,]\ge134,
 \qquad \operatorname{rank}_E\Psi\ge134-77=57.
 \label{eq:rank-over-E}
\end{equation}
The subtracted rank $77$ is the characteristic-zero theorem of P02. Its value is not inferred merely from rank $77$ after reduction.

Every embedding $E\hookrightarrow\mathbb C$ is injective. It preserves the nonvanishing of the base and obstruction minors, of the normalization factors, and of $q$. Thus \eqref{eq:rank-over-E} holds at every one of the fifty exceptional parameter pairs, including both coupling signs. Checking the second residue $t=54$ provides an additional computational check; the field argument supplies the coverage of all complex embeddings.

\section{Regularity of the smoothable component and its intersection}
\label{sec:smoothness}

\begin{theorem}
\label{thm:component-regularity}
At every exceptional parameter pair, $R_X=\mathcal O_{S,p}$ is regular of dimension $221$. The local ring of the scheme-theoretic intersection $B\cap S$ is regular of dimension $220$. Moreover
\[
 \dim(T_pH/T_pS)=\operatorname{rank}\Psi=57.
\]
\end{theorem}

\begin{proof}
The open locus of seventeen distinct points is irreducible of dimension
$17\cdot13=221$, as it is the finite quotient of the open ordered
configuration locus in $(\mathbb A^{13})^{17}$. Its reduced closure $S$
has local dimension $221$ at $p$. The surjection
\eqref{eq:saturated-surjection} gives the first inequality below.
For the upper bound, combine $\dim T_pH\le278$ from
\eqref{eq:ambient-tangent-cubic} with Proposition~\ref{prop:inverse-image-bound}
and the characteristic-zero rank bound \eqref{eq:rank-over-E}:
\begin{equation}
 221\le\dim R_X\le\operatorname{edim}R_X
     =\dim T_pX\le278-57=221.
 \label{eq:dimension-squeeze}
\end{equation}
Hence $R_X$ is regular. In particular it is a domain
\cite[Lemma~10.106.2]{Stacks}. The kernel of its surjection onto $\mathcal O_{S,p}$ is prime. If it were nonzero, a chain of primes above it could be lengthened by the zero prime of $R_X$, so its quotient would have smaller dimension. The equal dimensions therefore force a zero kernel. Regularity at this closed point over $\mathbb C$ is equivalent to smoothness
\cite[Lemma~10.140.5]{Stacks}.

We can now identify the quotient detected by the third-slice variations.
Let $\overline{\mathcal D}:\operatorname{Sym}_{13}\to T_pH/T_pS$ be the test-direction map $\mathcal D$ followed by the quotient.
Since $X=S$ locally, \eqref{eq:tangent-necessity} gives $\ker\overline{\mathcal D}\subseteq\ker\Psi$. Thus
\[
 57\le\operatorname{rank}\Psi\le\operatorname{rank}\overline{\mathcal D}
    \le\dim(T_pH/T_pS)=57 .
\]
Both kernels have codimension $57$ in the same space, so they are equal.
The map $\overline{\mathcal D}$ is surjective and induces an isomorphism
$\operatorname{Sym}_{13}/\ker\Psi \simeq T_pH/T_pS$.

The scheme-theoretic intersection has local ring
\[
 \mathcal O_{B\cap S,p}=\mathcal O_{S,p}/(z).
\]
The actual smoothing arc is local, and sends $z$ to $q\epsilon$ with $q\ne0$. If $z$ lay in $\mathfrak m_{S,p}^2$, its image would lie in $(\epsilon^2)$, a contradiction. Consequently $z$ is part of a regular system of parameters in the regular local ring $\mathcal O_{S,p}$. Its quotient is regular of dimension $220$
\cite[Lemma~10.106.3]{Stacks}. This proves smoothness with the intersection's scheme structure and makes it a smooth Cartier divisor on $S$ near $p$.
\end{proof}

The tangent hyperplane $T_pB=\ker dz_p$ meets $T_pS$ in $T_p(B\cap S)$ of dimension $220$. The arc represents a nonzero class in the one-dimensional quotient $T_pH/T_pB$.

The intersection has codimension one on $S$ and codimension $57$ on $B$.

\subsection{The scheme structure of the union}

We finish the proof of Theorem~\ref{thm:main} in the actual local ring.
The isomorphism in Theorem~\ref{thm:component-regularity} gives
$J=I_{S,p}$. Since $J\subseteq(0:z^2)\subseteq T\subseteq I_{S,p}$,
the annihilator stabilizes after the first power. If $za\in (z)\cap J$,
then $z^2a=0$, whence $a\in J$ and $za=0$. Thus $I_{B,p}\cap I_{S,p}=0$.
The difference of the two quotient maps gives an exact sequence
\[
 0\longrightarrow R\longrightarrow R/(z)\oplus R/J
 \longrightarrow R/((z)+J)\longrightarrow0.
\]
Indeed, two branch elements lift to a common element of $R$ precisely
when they agree modulo the sum of the ideals. This proves the claimed
fibre-product description. Both factors are regular local domains, so
their subring $R$ is reduced.

Complete this sequence at the maximal ideal of $R$. Completion is
exact on finite modules over a Noetherian local ring, and the quotient
rings carry their own maximal-ideal topologies. Choose $u_1,\ldots,u_{220}\in\widehat R$ lifting a regular system of
parameters of the completed intersection ring. Their images on $S$,
together with $z$, form a regular system of parameters. On $B$ the
cotangent map to the intersection is surjective with kernel of dimension
$277-220=57$. The intersection ideal on $B$ represents this kernel:
any element mapping into the square of the target maximal ideal can be
adjusted by an element of the square of the source maximal ideal.
Since $I_{S,p}\widehat R$ maps onto that intersection ideal, choose
$v_1,\ldots,v_{57}\in I_{S,p}\widehat R$ whose images on $B$ represent
a basis of the kernel. Together with the images of the $u_i$ they form
a regular system of parameters on $B$, and each $v_j$ restricts to zero on $S$.

All three complete regular local rings have the same coefficient
field $\C$. In the resulting power-series coordinates, restriction to
the intersection sets $z=0$ on $S$ and $v_1=\cdots=v_{57}=0$ on $B$.
A compatible pair of series $f(u,v),g(u,z)$ lifts to
$f(u,v)+g(u,z)-f(u,0)$. The series restricting to zero on both
branches form the ideal $(z)\cap(v_1,\ldots,v_{57})=(zv_1,\ldots,zv_{57})$.
This proves \eqref{eq:ambient-model}. The coordinates are noncanonical.
The argument takes place at each complex embedding covered by
\eqref{eq:rank-over-E}, including both coupling signs.

\section{Scope and assurance}
\label{sec:assurance}

\subsection{Scope of the model}

At each of the fifty specified embedded points, Theorem~\ref{thm:main}
identifies both the local scheme and its formal coordinates under the
premises of Section~\ref{sec:premises}. Along the smooth intersection
the two branches share $220$ parameters. Their complementary directions
have dimensions $57$ and one. The theorem is local at these points.

\subsection{Research standard, status and verification}

The author's own \emph{AI Assisted Mathematical Research Public Release
Standard} (AIM-R), normative version~2.6, editorial edition~2
\cite{AIMR}, governs the intended later release process. It is a
project research and disclosure standard, not external certification.
The conclusions of Theorem~\ref{thm:main} remain provisional
conditional results. Their support combines the written local-algebra
argument with exact field arithmetic and a finite determinant
certificate, while the P02 antecedents retain their recorded assurance
status.

\subsection{AI assistance and actual human assessment}

Robert Barritz directed the research and takes responsibility for the paper. ChatGPT drafted the manuscript, Codex developed and checked the local argument, and Claude and GPT reviewed the proofs. Claude supplied the tangent calculation for Lemma 2.1. The extent of the author's mathematical reading is undocumented.

\subsection{Tools and computational resources}

The local checks use exact rational arithmetic in the degree-$50$
field and exact arithmetic modulo $1039$. The portable quick replay
uses Python's standard library; the full local replay additionally
uses python-flint~0.9.0 and NumPy for the reviewer reconstruction. This edition used Python~3.14.6 and
MiKTeX's pdfLaTeX. Both local replay levels completed in the
preparation environment; detailed commands, versions, outcomes and
elapsed times are recorded in the companion. No numerical
root approximation or floating-point rank decision enters the proof.
The full P02 antecedent pipeline was not rerun.

\subsection{Reproducibility and supporting material}

The companion \texttt{FAS\_PAPER\_P03\_V02\_SUPPORT.zip} includes the editable source, coordinate and minor arrays, frozen handoffs and P02 support. The root report is
\begin{center}\texttt{Verification\_and\_Reproducibility\_Report.md}.\end{center}
It maps each claim to the proof, certificates and scope of review. From the extracted root run
\begin{verbatim}
python -B verify_support.py
python -B replay.py quick --work-dir p03-quick
python -B replay.py full --work-dir p03-full
\end{verbatim}
Use a new directory for each replay. The full run adds the field contraction, both second-review programs, all $5{,}187$ projected entries at $t=985$, and kernel and rank checks at both finite-field signs. It computes the graded tangent spaces of Lemma~\ref{lem:ambient} directly from the six residue pairs. It also compares the first-annihilator reviewer program's two regenerated arithmetic records with its archived results. On Windows, \texttt{py -3} may replace \texttt{python}. See \path{README.md} for the replay and \path{BUILD.md} for rebuilding the PDF.

\subsection{Reuse and declarations}

The author's original text, code and data in this edition are offered
under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0~1.0}.
Third-party works, dependencies and inherited license notices retain
their applicable rights. This is Version~2 of the preprint, dated 25 November 2026.

\subsection{Corrections}

Send corrections to Robert Barritz through
\url{https://tally.so/r/XxVr7O}, identifying this edition, the affected
statement or file, and the supporting calculation or argument.
Any material correction should preserve the returned edition and
identify a successor with corresponding proof and verification changes.

\end{document}